\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[margin=2.80cm,top=2.62cm,bottom=2.76cm,footskip=1.25cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo}
\usepackage{microtype,enumitem,parskip,mathtools}
\usepackage{tikz}
\usetikzlibrary{backgrounds}
\definecolor{ink}{RGB}{24,56,107}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Six-cycles in subgraphs of large minimum degree. A counterexample to Thomassen's conjecture},
  pdfauthor={Raphael Steiner and Benny Sudakov}]{hyperref}
\usepackage{bookmark}
\setlist{itemsep=.28em,topsep=.35em,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[section]
\newtheorem{conj}[thm]{Conjecture}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{obs}[thm]{Observation}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\av}{\overline d}
\newcommand{\eps}{\varepsilon}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lemref}[1]{Lemma~\ref{#1}}
\newcommand{\thmref}[1]{Theorem~\ref{#1}}
\newcommand{\propref}[1]{Proposition~\ref{#1}}
\newcommand{\conjref}[1]{Conjecture~\ref{#1}}
\newcommand{\boldpar}[1]{\smallskip\textbf{#1.}\enspace}
\title{\textbf{Six-cycles in subgraphs of large minimum degree}\\[.3em]
\large A counterexample to Thomassen's conjecture}
\author{Raphael Steiner \and Benny Sudakov}
\date{\today}

\begin{document}
\maketitle
\begin{abstract}
In 1983, Thomassen conjectured that for all $k,g\in\N$ there exists an integer $d=d(k,g)$ such that every graph of minimum degree at least $d$ contains a subgraph of minimum degree at least $k$ and girth at least $g$. In 2004, K\"uhn and Osthus proved this conjecture for $g\le 6$.

In this paper, we disprove Thomassen's conjecture for every $g\ge 7$. More precisely, we construct bipartite graphs of girth six and arbitrarily large minimum degree in which every $C_6$-free subgraph is $100$-degenerate. In particular, even if we only ask to get rid of the cycles of length six, we cannot in general retain unbounded average degree.
\end{abstract}

\section{Introduction}

How much can we restrict the local structure of a graph by passing to a subgraph, while retaining a given global property of the graph? To give an example, it is well-known that there exist graphs of arbitrarily large minimum degree and girth. In fact, a classical result of Erd\H{o}s~\cite{Erd} asserts that there even exist graphs of arbitrarily large chromatic number and girth.\footnote{Recall that every graph of chromatic number at least $k+1$ has a subgraph of minimum degree at least $k$. Indeed, take a vertex-minimal subgraph of chromatic number at least $k+1$. If it contained a vertex of degree less than $k$, we could delete it, color the remaining graph with $k$ colors and then extend this coloring to the deleted vertex.} One may now ask whether graphs of large minimum degree and girth can be found \emph{within every graph} of sufficiently large minimum degree. In 1983, Thomassen~\cite{Tho} conjectured that this is indeed the case.

\begin{conj}[Thomassen 1983, \cite{Tho}]\label{conj}
For every $k,g\in\N$ there exists $d=d(k,g)\in\N$ such that every graph of minimum degree at least $d$ contains a subgraph of minimum degree at least $k$ and girth at least $g$.
\end{conj}

Here and throughout the paper, $\N$ denotes the set of positive integers. All graphs are finite and simple, and we give forests infinite girth. We denote the minimum, average and maximum degree of a non-empty graph $G$ by $\delta(G),\av(G)$ and $\Delta(G)$, respectively. All subgraphs considered in this paper are allowed to be non-induced.

It is easy to see that replacing minimum degree by average degree in both places in \conjref{conj} gives an equivalent conjecture. Indeed, every graph of average degree at least $2k$ contains a non-empty subgraph of minimum degree at least $k$. To see this, iteratively delete vertices of degree less than $k$ as long as possible. If we deleted all the vertices, we would have deleted strictly fewer than $k|V(G)|$ edges, a contradiction. Clearly, the girth cannot decrease in the course of this procedure.

For $g\le 4$, \conjref{conj} follows immediately by considering a maximum cut. Indeed, every vertex has at least as many neighbors on the other side of the cut as on its own side, since otherwise moving it to the other side would increase the size of the cut. Hence, every graph $G$ has a spanning bipartite subgraph of minimum degree at least $\delta(G)/2$. The first non-trivial case of \conjref{conj} is therefore to get rid of the $4$-cycles in a bipartite graph. This was accomplished in a breakthrough result by K\"uhn and Osthus in 2004.

\begin{thm}[K\"uhn and Osthus~\cite{KO}]\label{ko}
For every $k\in\N$ there exists $d\in\N$ such that every graph of average degree at least $d$ contains a $C_4$-free subgraph of average degree at least $k$.
\end{thm}

An alternative proof of \thmref{ko} was given by Dellamonica, Koubek, Martin and R\"odl~\cite{DKMR}. Subsequently, Montgomery, Pokrovskiy and Sudakov~\cite{MPS} improved the double-exponential upper bound on $d$ in terms of $k$ to $2^{O(k^2\log k)}$. Applying \thmref{ko} to a bipartite subgraph as above, and then passing to a subgraph of large minimum degree, proves \conjref{conj} for $g\le 6$.

It is worth pointing out that, for regular graphs, \conjref{conj} is an easy consequence of the probabilistic method for \emph{every} $g$. Indeed, given an $r$-regular graph on $n$ vertices, let us retain each edge independently with probability $p=4k/r$, where $r$ is sufficiently large in terms of $k$ and $g$. The expected number of edges retained is $2kn$. On the other hand, for each $\ell\ge 3$ there are at most $nr^{\ell-1}$ cycles of length $\ell$, since it suffices to specify a starting vertex and the first $\ell-1$ steps along the cycle. Hence, the expected number of cycles of length less than $g$ retained is at most
\[
  \sum_{\ell=3}^{g-1} nr^{\ell-1}p^\ell
  =\frac nr\sum_{\ell=3}^{g-1}(4k)^\ell<kn.
\]
It follows that for some outcome we can delete one edge from each remaining short cycle and still be left with more than $kn$ edges, as desired.

It would thus suffice to show that every graph of sufficiently large average degree contains a regular subgraph of large degree. Unfortunately, already in 1995, Pyber, R\"odl and Szemer\'edi~\cite{PRS} constructed graphs of arbitrarily large average degree which contain no $r$-regular subgraph for any $r\ge 3$. On the positive side, a result of Janzer and Sudakov~\cite{JS}, resolving the Erd\H{o}s--Sauer problem on regular subgraphs, implies that an average degree of at least $C(k,g)\log\log(\Delta(G)+4)$ suffices to guarantee the conclusion of \conjref{conj}. This improved upon an earlier result of Dellamonica and R\"odl~\cite{DR}.

We are thus led to the following very concrete question. Given a bipartite graph of girth six and huge minimum degree, can we always find a subgraph of large minimum degree without a single cycle of length six? By the above discussion, an affirmative answer to this question would settle the cases $g=7,8$ of \conjref{conj}. As the main result of this paper, we answer this question in the negative.

\begin{thm}\label{main}
For every $d\in\N$ there exists a bipartite graph $G$ of girth six and minimum degree at least $d$ such that every $C_6$-free subgraph of $G$ is $100$-degenerate.
\end{thm}

Recall that a graph is called $k$-degenerate if each of its non-empty subgraphs has a vertex of degree at most $k$. In particular, every non-empty $C_6$-free subgraph $H$ of the graph in \thmref{main} satisfies $\av(H)<200$. Indeed, by successively removing vertices of degree at most $100$ we count every edge exactly once, and the last vertex removed has degree zero. Note also that every copy of $C_6$ in $G$ is induced, since a chord of such a cycle in a bipartite graph would give rise to a $4$-cycle.

\begin{cor}\label{cutoff}
For a fixed $g\in\N$, the statement of \conjref{conj} holds for every $k\in\N$ if and only if $g\le 6$.
\end{cor}
\begin{proof}
The positive direction follows from \thmref{ko} as explained above. For $g\ge 7$ we can take $k=101$ to disprove \conjref{conj}, since every graph of girth at least $g$ is $C_6$-free.
\end{proof}

In this sense \thmref{main} disproves Thomassen's conjecture in the strongest possible form with respect to the girth. It would be interesting to determine the smallest constant which can replace $100$ in \thmref{main}.

\boldpar{Organization}In \sect{overview} we reformulate the problem in terms of tables and explain the main ideas of our proof. In \sect{geometry} we introduce the set of rows of our table and state the two properties of its entries we will need. In \sect{density} we show how to deduce \thmref{main} from these properties. In Sections~\ref{lists} and~\ref{encoding} we describe how to fill in the table and establish the first property. Sections~\ref{links} and~\ref{trees} are devoted to the proof of the second property. Finally, in \sect{finish} we put everything together.

\section{An overview of the proof}\label{overview}

\subsection{Tables and cycles of length six}

Let $d$ be a large positive integer. We shall construct a table with $d$ columns, where the sets of symbols used in different columns are disjoint. Given such a table, we define a bipartite graph $G$ with one part consisting of the rows of the table and the other part consisting of all the symbols appearing in the table. Each row is adjacent to the $d$ symbols occurring in that row. Thus, if the number of symbols is at most the number of rows, then $\av(G)\ge d$. The idea of using many disjoint sets of vertices on one side of a bipartite graph and giving each vertex on the other side one neighbor in each of these sets also appears in the construction of Pyber, R\"odl and Szemer\'edi~\cite{PRS} mentioned above.

Two distinct rows agree in two columns if and only if they have two common neighbors in $G$. Consequently, to exclude $4$-cycles, we shall require that any two distinct rows agree in at most one column. We call such a table \emph{linear}. A cycle of length six corresponds to the following configuration, which we call a \emph{triangle} in the table.
\begin{equation}\label{picture}
\begin{array}{c|ccc}
 & i & j & k\\ \hline
 X & a & b & \cdot\\
 Y & a & \cdot & c\\
 Z & \cdot & b & c
\end{array}
\qquad\qquad
\begin{tikzpicture}[baseline=-.55ex,scale=.82]
\foreach \ang/\lab in {150/X,30/Y,-90/Z}{
  \coordinate (\lab) at (\ang:1.16);
  \fill (\lab) circle(2.1pt) node[shift={(\ang:.32)}] {$\lab$};}
\foreach \ang/\lab in {90/a,-30/c,210/b}{
  \coordinate (\lab) at (\ang:1.16);
  \draw[fill=white] (\lab) circle(2.1pt) node[shift={(\ang:.32)}] {$\lab$};}
\begin{scope}[on background layer]
\draw (X)--(a)--(Y)--(c)--(Z)--(b)--cycle;
\end{scope}
\end{tikzpicture}
\end{equation}
Here $X,Y,Z$ are distinct rows, $i,j,k$ are distinct columns and we do not specify the entries marked by dots. To see the converse, note that the three symbols on any $6$-cycle have to belong to distinct columns, since any two of them occur together in some row.

Passing to a subgraph of $G$ amounts to erasing entries of the table and possibly discarding isolated vertices. We thus want to force a triangle whenever at least $101$ entries are left in each non-empty row and each symbol still present occurs at least $101$ times, provided that at least one entry is left.

\subsection{A table with three columns}

Let us first consider the simpler problem where we are given the three columns $i,j,k$ in which we would like to find our triangle, and where a positive fraction of the rows retain all three entries. We identify a table with three columns with a set of triples, distinguishing between the same symbol in different coordinates. As usual, we write $[h]:=\{1,\ldots,h\}$.

The following lemma is an immediate consequence of the celebrated $(6,3)$-theorem of Ruzsa and Szemer\'edi~\cite{RS}. Indeed, in a linear table, three distinct triples span at most six symbols if and only if they form a triangle. To see this, each pair of triples can share at most one symbol, so to reduce the number of symbols from nine to six we need all three pairs to intersect, with three distinct intersections. Thus the $(6,3)$-theorem implies that every triangle-free subtable of a linear table in $[h]^3$ has $o(h^2)$ rows. Linear tables with $h^2/16$ rows are easy to construct, e.g., by restricting the addition table of $\mathbb Z/h\mathbb Z$ to $h/4$ rows and $h/4$ columns. For the sake of completeness we give a short elementary probabilistic proof of the precise statement we need.

\begin{lem}\label{small}
For every $\eps\in(0,1)$ there is a positive integer $h$ divisible by four and a linear table $\cT\subseteq [h]^3$ with $m=h^2/16$ rows such that every subset of at least $\eps m$ of its rows contains a triangle.
\end{lem}

\begin{proof}
Given $\cB\subseteq[h]^3$, let $\cB_{12},\cB_{13},\cB_{23}$ denote the three projections of $\cB$ onto pairs of coordinates. We first observe that if $\cB$ contains no triangle, then
\[
 \cB=\{(a,b,c)\in[h]^3\mid (a,b)\in\cB_{12},\
          (a,c)\in\cB_{13},\ (b,c)\in\cB_{23}\}.
\]
Indeed, the inclusion from left to right clearly holds. If a triple on the right hand side did not belong to $\cB$, then the three rows witnessing the three pairs would be distinct, since any two of the pairs determine the triple. These rows would form a triangle as in~\eqref{picture}. In particular, there are at most $2^{3h^2}$ possibilities for $\cB$.

Now let $h$ be a sufficiently large multiple of four. We fill in an $(h/4)\times(h/4)$ array in some fixed order, choosing at each step an element of $[h]$ uniformly at random among those which have so far appeared neither in the row nor in the column of the current cell. Take as our table $\cT$ the set of all triples $(a,b,c)$ such that the cell in row $a$ and column $b$ received the entry $c$. The fact that every cell receives a unique entry and the two restrictions on the choice of $c$ imply that $\cT$ is linear.

At each step at least $h-2(h/4-1)>h/2$ choices are available. Hence, for any fixed set of $s$ triples, the probability that all of them occur in $\cT$ is at most $(2/h)^s$. This is clear if two of them prescribe different entries in the same cell or use cells outside the array. Otherwise, expose the cells in the given order and use the above bound on the conditional probability at each of the $s$ prescribed cells. Taking $s=\lceil\eps m\rceil$, it follows by a union bound that the probability that $\cT$ contains a triangle-free set of $s$ rows is at most
\[
  2^{3h^2}(2/h)^s
  \le \exp\left(3h^2\log 2-\frac{\eps h^2}{16}\log(h/2)\right)=o(1).
\]
This proves the lemma.
\end{proof}

\subsection{How to find the three columns}

In order to apply \lemref{small}, we will associate with each triple of columns a partition of the set of rows into what we call \emph{cubes}. We will fill in the table in such a way that, within any one cube, retaining the three entries in question on even a very small positive fraction of its rows forces a triangle. There is an obvious difficulty with this approach. A subgraph of large minimum degree may use only a tiny fraction of all the rows. Even worse, having picked the three columns, we might be left with just one row in each of the corresponding cubes.

How can we then hope to find a cube containing many of the rows we are interested in? The idea is to reserve, in every remaining row, the \emph{last three} entries which have not been erased. We will use the other entries of the row to find a cube for the reserved triple. More precisely, we order the triples of columns according to their smallest element. In this way, every triple containing one of the non-reserved entries of a row comes earlier than its reserved triple.

For each of the non-reserved entries we look at the other occurrences of the same symbol. We shall arrange things in such a way that, with few exceptions, this gives us a large set of remaining rows in a two-dimensional part of an earlier cube, which we call a \emph{square}. We shall find three fixed choices of a column and an earlier position such that, for many remaining rows with the same reserved triple, all three corresponding squares contain many remaining rows. The main point will be to use these squares to reach many rows in a common later cube.

To illustrate the reason for this, consider three elements $x,y,z$ of a field and carry out the following three operations in the indicated order,
\[
 z\leftarrow z+uy,\qquad y\leftarrow y+ax,\qquad z\leftarrow z+vy.
\]
At the end we have
\[
 y'=y+ax,\qquad z'=z+(u+v)y+avx.
\]
Thus, if $ax\ne 0$, even after prescribing both $a$ and $u+v$ we can still give $z'$ any value we like. What will be important for us is that we can make these operations in earlier squares, keep a record of the total increments $a$ and $u+v$ there, and nevertheless vary a coordinate needed for a later cube. Of course, we are only allowed to use rows which are still present after the erasures. We will deal with this additional difficulty by a double counting argument in \sect{density}.

\section{The set of rows}\label{geometry}

From now on, let $d\ge 201$ be fixed. We consider the complete graph on the set $[d]$ of columns, and write $E:=\binom{[d]}2$, $n:=|E|$ and $T:=\binom d3$. We use $ij$ to denote the edge $\{i,j\}$. Our construction has $T$ stages, corresponding to the triples $\Delta_1,\ldots,\Delta_T$ in $\binom{[d]}3$, ordered such that $\min\Delta_1\le\ldots\le\min\Delta_T$. We break ties arbitrarily.

At stage $t$ we use $J_t$ consecutive \emph{positions}. We number all positions of all stages consecutively, starting with $1$, and denote the set of positions of stage $t$ by $P_t$. The reason for using more than one position for a given triple will become apparent in \sect{encoding}. For now, one can think of $J_t=1$.

At a position $p\in P_t$ with $\Delta_t=\{i,j,k\}$ we have three \emph{axes}, indexed by the edges $jk,ik,ij$, respectively. We call $jk$ the edge opposite $i$ and use analogous terminology for $ik$ and $ij$. Along the axis $(p,e)$ we will perform operations which read the coordinate indexed by $e$ in a vector and add multiples of it to the coordinates indexed by edges disjoint from $e$. We call $e$ the \emph{source} of the axis.

Why do we use the edges of a complete graph for this purpose? Observe that operations whose sources intersect commute, since neither of the operations changes the coordinate read by the other one. In particular, this applies to all the edges of a triangle and also to all the edges of a star. The intersection of the triangle on $i,j,k$ with the star at $i$ consists of precisely the two edges $ij,ik$. These will give rise to the two directions of an $i$-square.
\begin{center}
\begin{tikzpicture}[scale=.85]
\foreach \x in {0,6}{
\begin{scope}[xshift=\x cm]
\coordinate (i) at (0,1.25);
\coordinate (j) at (-1.1,0);
\coordinate (k) at (1.1,0);
\ifnum\x=0
\draw (j)--(k);
\node at (0,-1.03) {The triangle on $i,j,k$};
\else
\foreach \v in {-2.25,2.25}{\draw (i)--(\v,0); \fill (\v,0) circle(2pt);}
\node at (0,-1.03) {Part of the star at $i$};
\fi
\draw[ink,very thick] (j)--(i)--(k);
\fill (j) circle(2pt) node[below]{$j$};
\fill (k) circle(2pt) node[below]{$k$};
\fill (i) circle(2pt) node[above]{$i$};
\end{scope}}
\end{tikzpicture}
\end{center}

\subsection{Vectors and operations}

We next specify how many vectors we use. It will be important that, whenever an operation changes a vector at a later stage, we can also recover the parameter of this operation from a vector at the current stage. For this purpose we introduce the following set $\cV$ of indices, proceeding \emph{backwards} through the stages.

We start with a single index $\ast$ of stage $T+1$. Suppose that we have defined all indices of stages larger than $t$, and let $\cV_{>t}$ denote the set of these indices. For each $p\in P_t$, each $e\in\binom{\Delta_t}2$ and each $\beta\in\cV_{>t}$, we introduce a new index
\[
 \alpha=(p,e,\beta)
\]
of stage $t$. We call the vector indexed by $\alpha$ the \emph{private copy} of the vector indexed by $\beta$ for the axis $(p,e)$. The word copy refers only to the operations we will perform on the two vectors. Their initial values can be chosen independently. For instance, at stage $T$ we introduce $3J_T$ indices, and at stage $T-1$ we introduce $3J_{T-1}(1+3J_T)$ indices.

Let $q$ be a sufficiently large prime and let $\F:=\mathbb F_q$. By a projective vector we mean a non-zero vector in $\F^E$, where we identify two vectors if one is a non-zero scalar multiple of the other. Our ground set $\Omega$ consists of all tuples $x=(x^\beta)_{\beta\in\cV}$ of projective vectors. Write
\[
 N:=|\Omega|=\left(\frac{q^n-1}{q-1}\right)^{|\cV|}.
\]
We call elements of $\Omega$ rows, and call a row \emph{good} if $x^\beta_e\ne 0$ for all $\beta\in\cV$ and $e\in E$. Only good rows will receive entries. Since the fraction of projective vectors with a given coordinate equal to zero is $(q^{n-1}-1)/(q^n-1)$, the fraction of good rows is $1-o(1)$ as $q\to\infty$. Here we use that all the $J_t$ are fixed before choosing $q$.

A \emph{letter} on the axis $(p,e)$ of stage $t$ is a tuple
\[
 s=(s_{g,\beta}\mid g\in E,\ g\cap e=\emptyset,\ \beta\in\cV_{>t})
 \in\F^{c_t},\qquad c_t:=\binom{d-2}2|\cV_{>t}|.
\]
We fix an ordering of these coordinates on each axis and write $\cA_t:=\F^{c_t}$ and $Q_t:=|\cA_t|=q^{c_t}$. We also fix non-zero elements $\rho_{p,e,g}$ of $\F$ for all $p,e,g$ as above. These factors will only play a role in \sect{trees}.

For each $\beta\in\cV_{>t}$ and each $g$ disjoint from $e$, the operation corresponding to $s$ on $(p,e)$ makes the following two changes, where $\alpha=(p,e,\beta)$,
\begin{align}
 x^\beta_g&\longleftarrow x^\beta_g+
 \begin{cases}
 s_{g,\beta}x^\beta_e&\text{if }\beta\ne\ast,\\
 \rho_{p,e,g}s_{g,\ast}x^\ast_e&\text{if }\beta=\ast,
 \end{cases}\label{action}\\
 x^\alpha_g&\longleftarrow x^\alpha_g+s_{g,\beta}x^\alpha_e.\label{private}
\end{align}
All other coordinates remain unchanged. In particular, the factor $\rho_{p,e,g}$ does not occur in the private copy of $x^\ast$. Each of these operations is well-defined on projective vectors, since it is linear and invertible on each vector separately. Its inverse corresponds to the letter $-s$. Two successive operations on the same axis add their letters.

\subsection{Cubes, grids and squares}

We consider the following three partitions of $\Omega$ into orbits. In each case we start at a row and perform all the operations on the indicated axes, with arbitrary letters.
\begin{itemize}
\item A \emph{cube of stage $t$} is obtained by using all $3J_t$ axes of stage $t$.
\item An \emph{$i$-grid}, for $i\in[d]$, is obtained by using all axes whose sources contain $i$, over all stages.
\item An \emph{$i$-square at $p$}, where $p\in P_t$ and $i\in\Delta_t$, is obtained by using the two axes at $p$ whose sources contain $i$.
\end{itemize}
Within each of these families of operations all sources pairwise intersect. Thus the operations commute, and it suffices to use each axis once. An $i$-square at $p$ is contained both in an $i$-grid and in a cube of the corresponding stage.

\begin{obs}\label{unique}
In each of the three types of orbits containing a good row, the letters taking any given row of the orbit to any other row of the orbit are unique. In particular, such a cube has size $Q_t^{3J_t}$ and such a square has size $Q_t^2$.
\end{obs}
\begin{proof}
All the coordinates which are read by the operations in question remain unchanged, and hence non-zero, throughout the orbit. Suppose that a non-zero tuple of letters takes a row back to itself. Consider the first stage containing a non-zero letter, say on $(p,e)$, and let $s_{g,\beta}\ne 0$ be a component of this letter. In the private copy $\alpha=(p,e,\beta)$, the ratio $x^\alpha_g/x^\alpha_e$ is increased by $s_{g,\beta}$. No other operation at this stage changes this vector, and no later operation affects it either. This is a contradiction. Taking the difference of two tuples of letters proves uniqueness.
\end{proof}

Throughout the proof we always measure densities in the \emph{whole} orbit in $\Omega$, even after some of the rows have been discarded. Given a set $R$ of good rows and a number $\tau_t\in(0,1)$ for each stage $t$, we call a square $B$ of stage $t$ \emph{crowded} with respect to $R$ if $|B\cap R|\ge\tau_t|B|$. For $x\in R$, we call the entry $(x,i)$ \emph{sparse} with respect to $R$ if none of the $i$-squares containing $x$ is crowded. This definition makes sense even before we have specified the symbols in the table. Notice that an entry which is sparse stays sparse upon passing to any subset of $R$ containing its row.

We now state the two properties of our construction which we will use to find a $6$-cycle. In the following, pairs of entries are disjoint if no entry is used twice. In particular, entries in the same row and different columns may belong to different pairs.

\begin{prop}\label{table}
There are positive integers $J_t$, numbers $\tau_t\in(0,1)$ and integers $b_t\ge 2d$, $t\in[T]$, such that for every sufficiently large prime $q$ we can choose the factors in~\eqref{action} and construct a linear table on a set $U$ of at least $N/2$ good rows with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{dense} For every $t\in[T]$, every cube $C$ of stage $t$ and every $A\subseteq C\cap U$ with $|A|\ge |C|/b_t$, the rows of $A$ contain a triangle in the columns of $\Delta_t$.
\item\label{sparse} For every $R\subseteq U$, any collection of disjoint pairs of equal entries in the rows of $R$ which are sparse with respect to $R$ has size at most $16|R|$.
\end{enumerate}
Moreover, at each stage $t$ we may prescribe an arbitrarily large lower bound on $b_t$ depending on $d$ and the parameters of the preceding stages, before choosing $J_t$ and $\tau_t$.
\end{prop}

\section{Finding a cycle of length six}\label{density}

In this section we assume \propref{table}. We first explain how to make use of property~\ref{sparse}. Consider a non-empty subgraph of the incidence graph of the table of minimum degree at least $101$, and call the entries corresponding to its edges \emph{retained}. Denote by $R$ the set of its row vertices, by $r:=|R|$ and by $\ell$ the number of retained entries. We have $\ell\ge 101r$, and the number of distinct symbols among the retained entries is at most $\ell/101$. In each row in $R$ we reserve the three retained entries with largest column indices. All densities of squares in this section are measured with respect to $R$, irrespective of which entries of a row have been retained.

\begin{lem}\label{pattern}
There exist a stage $t$, a subset $V\subseteq R$, three distinct columns $i_1,i_2,i_3$ and positions $p_1,p_2,p_3$ of stages $t_1,t_2,t_3<t$, respectively, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The reserved columns of every row in $V$ are precisely the elements of $\Delta_t$.
\item For $j\in[3]$ we have $i_j\in\Delta_{t_j}$ and the $i_j$-square at $p_j$ through each row in $V$ is crowded.
\item We can color the columns red and blue in such a way that $i_j$ is red and both other columns in $\Delta_{t_j}$ are blue, for each $j\in[3]$.
\end{enumerate}
Moreover, $|V|\ge\eta_t r$, where
\[
  \eta_t:=\frac{1}{d^4 T^4(1+\sum_{w<t}J_w)^3}.
\]
\end{lem}
\begin{proof}
Consider the retained entries which are sparse and have not been reserved. Pair these within each symbol, leaving at most one such entry unpaired per symbol. By property~\ref{sparse} we have formed at most $16r$ pairs. Thus the number of retained, non-reserved entries which are \emph{not} sparse is at least
\[
 \ell-3r-32r-\ell/101\ge 65r.
\]
For each of these entries $(x,i)$ choose a position $p$ for which the $i$-square at $p$ containing $x$ is crowded.

Color the columns independently and uniformly at random red or blue. Keep a choice $(x,i,p)$ if $i$ is red and the two other columns at $p$ are blue. Each choice is kept with probability $1/8$, so there is a coloring keeping more than $8r$ choices. Fix such a coloring. If $r'$ rows have at least three choices left, then there are at most $dr'+2r$ choices left in total. In particular, $r'\ge r/d$.

For each of these $r'$ rows, pick three of its remaining choices. They necessarily concern distinct columns, since we made only one choice per entry. By the pigeonhole principle we can fix the stage $t$ of the reserved triple, the three columns $i_1,i_2,i_3$ and the three stages $t_1,t_2,t_3$ of our choices, losing a factor of at most $Td^3T^3$. For each $j\in[3]$ we have
\[
  \min\Delta_{t_j}\le i_j<\min\Delta_t,
\]
since the entry in column $i_j$ was retained but not reserved. Hence $t_j<t$. We may therefore also fix the three positions at a further cost of at most $(1+\sum_{w<t}J_w)^3$, proving the lemma.
\end{proof}

We stress that the lower bound on $|V|/r$ only involves numbers $J_w$ for $w<t$. This will be crucial when choosing $b_t$.

Fix the objects given by \lemref{pattern} and write $\eta:=\eta_t$, $\tau:=\min_{j\in[3]}\tau_{t_j}$. Put $t_0:=\max\{t_1,t_2,t_3\}$ and $\cL:=\cV_{>t_0}$. We refer to the vectors with indices in $\cL$ as \emph{late} and to the others as \emph{early}. In particular, $x^\ast$ is late. Observe that fixing all the early vectors and varying all the late vectors arbitrarily gives a union of entire cubes of stage $t$. Indeed, an operation of stage $t$ changes only vectors of stages at least $t>t_0$.

For each $j\in[3]$ we have two sources at $p_j$ containing $i_j$. We will refer to these six edges as the \emph{chosen sources}. There is at most one edge in $E$ meeting all six chosen sources. To see this, such an edge misses at least one of the three red vertices $i_j$. Hence it must join the two blue neighbors of that vertex among the chosen sources. But then it misses all three red vertices and must join the two blue neighbors of each of them. Let $o$ be this unique edge if it exists, and otherwise let $o$ be any edge with both endpoints blue. In either case $o$ is different from all the chosen sources.

On each late vector we now use the representative satisfying $x_o^\beta=1$ whenever this is possible. This is the reason for having chosen projective vectors in our construction. On each early vector $\alpha=(p,e,\beta)$ we similarly normalize $x^\alpha_e=1$. These normalizations are possible for every good row. Set $W:=\F^{\cL}$. For $g\in E\setminus\{o\}$, a \emph{$g$-line} is obtained by fixing all the early vectors and all the coordinates of the normalized late vectors except for the tuple $(x^\beta_g)_{\beta\in\cL}$, which we let vary over $W$. Every such line has size $|W|$.

\begin{lem}\label{rich}
Let $\lambda:=\eta\tau/(4n)$ and $\mu:=\lambda^3/2$. For every $g\in E\setminus\{o\}$ and every $S\subseteq V$ with $|S|\ge |V|/n$, there exists a $g$-line containing at least $\mu|W|$ elements of $S$.
\end{lem}
\begin{proof}
By the choice of $o$, we may pick a chosen source $e$ disjoint from $g$. We next pick a chosen source $f$ disjoint from $e$ and different from $g$. Indeed, each of the other two red vertices is incident with a chosen source disjoint from $e$, since we need only avoid the blue endpoint of $e$. These two sources are distinct, so at least one of them is different from $g$.

Consider the following two families of operations on the axes corresponding to $f$ and $e$ at their respective chosen positions. We specify their effect on the late vectors, for every $\beta\in\cL$, by
\begin{align*}
 A(a)\colon\quad &x^\beta_e\longleftarrow x^\beta_e+a x^\beta_f
                  &&(a\in\F),\\
 B(u)\colon\quad &x^\beta_g\longleftarrow x^\beta_g+u_\beta x^\beta_e
                  &&(u\in W).
\end{align*}
All components of the two letters not needed for these operations are set to zero. For $\beta=\ast$ we divide the corresponding component of the letter by the non-zero factor in~\eqref{action}. Both operations are possible since every late vector occurs after both of the chosen positions. The only other vectors changed by these operations are their respective private copies in~\eqref{private}. These copies are early and are distinct for the two operations. In particular, neither operation changes the private copies modified by the other one. In each such copy the source coordinate is normalized to $1$, so the changes are linear in the parameters. Also, neither $e$ nor $g$ equals $o$, so the normalizations of the late vectors are preserved.

In particular, $A(a)$ followed by $A(a')$ has the same effect as $A(a+a')$, and similarly for the $B$-operations. Let us call the orbits of the first family $A$-lines and those of the second family $B$-lines. By Observation~\ref{unique}, the ones meeting $S$ have sizes $q$ and $|W|$, respectively. Every $A$-line meeting $S$ lies in one of the crowded squares for the position of $f$. As these squares form part of a partition of $\Omega$, their total size is at most $r/\tau$. The same bound holds separately for the $B$-lines meeting $S$.

Starting with $S$, as long as there exists an $A$-line or a $B$-line which contains a positive fraction less than $\lambda$ of its points in the current set, remove all these points. Each line is used at most once. Thus in total we remove at most
\[
 2\lambda r/\tau=\frac{\eta r}{2n}\le\frac{|S|}2
\]
points. Let $S'$ be the resulting non-empty set.

Fix $x\in S'$. Starting at $x$, perform in this order the operations
\[
 B(u),\qquad A(a),\qquad B(v),
\]
requiring that all three rows reached belong to $S'$ and that $a\ne 0$. At each of the two $B$-steps we have at least $\lambda |W|$ choices, and at the $A$-step at least $\lambda q-1$ choices. Consequently, for $q\ge 2/\lambda$ the number of triples $(u,a,v)$ we obtain is at least
\[
 \lambda^2|W|^2(\lambda q-1)\ge \mu q|W|^2.
\]
There are at most $q|W|$ choices for the pair $(a,u+v)$. Fixing one of them, we are left with at least $\mu|W|$ triples.

We claim that their endpoints are distinct points on the same $g$-line. In fact, the changes on the early vectors are determined by $a$ and $u+v$, by the observation about the private copies above. On a late vector $\beta$ the final values at $e$ and $g$ are, respectively,
\[
 x^\beta_e+a x^\beta_f\qquad\text{and}\qquad
 x^\beta_g+(u_\beta+v_\beta)x^\beta_e+a v_\beta x^\beta_f.
\]
Here we used $f\ne g$, so the first operation does not change $x^\beta_f$. All other coordinates remain unchanged. As $x$ is good and $a\ne 0$, the last expression uniquely determines $v_\beta$. Thus the endpoint determines $v$, and hence also $u$. We have found at least $\mu|W|$ distinct points of $S'\subseteq S$ on the same $g$-line, as desired.
\end{proof}

\begin{lem}\label{findcube}
There is a cube $C$ of stage $t$ such that $|V\cap C|\ge \frac12\mu^{n-1}|C|$.
\end{lem}
\begin{proof}
We apply a second deletion procedure, this time starting with $V$. Whenever for some $g\ne o$ a $g$-line contains at least one but fewer than $\mu|W|$ points of the current set, delete all these points and charge them to $g$.

Suppose towards a contradiction that all points are deleted. Then for some $g\ne o$ the set $S$ of points charged to $g$ has size at least $|V|/(n-1)$. On any given $g$-line, all points of $S$ on that line must have been deleted in a single step, since the $g$-lines partition the normalized space. Consequently, every $g$-line contains fewer than $\mu|W|$ points of $S$, contradicting \lemref{rich}.

Start at an arbitrary point of the remaining set and consider the $n-1$ elements $g$ of $E\setminus\{o\}$ in some fixed order. At the step corresponding to $g$, choose any point of the remaining set on the $g$-line through the current point. There are at least $\mu|W|$ choices at each step, and two different sequences of choices lead to distinct points, since we never change a coordinate again once we have chosen it. We have thus found at least $(\mu|W|)^{n-1}$ points of $V$ with the same early vectors.

The number of rows of $\Omega$ with these early vectors, including those for which the normalization at $o$ is impossible, is
\[
 \left(\frac{q^n-1}{q-1}\right)^{|\cL|}
 =|W|^{n-1}\left(1+q^{-1}+\ldots+q^{1-n}\right)^{|\cL|}
 \le 2|W|^{n-1}
\]
for sufficiently large $q$. As noted before, these rows form a union of whole cubes of stage $t$. Taking a weighted average over these cubes proves the lemma.
\end{proof}

\begin{proof}[Proof of \thmref{main} assuming \propref{table}]
For $t\in[T]$, put $\tau_{<t}:=\min(\{1\}\cup\{\tau_w\mid w<t\})$ and require that
\begin{equation}\label{bfirst}
 b_t\ge 2\left(\frac12\left(\frac{\eta_t\tau_{<t}}{4n}\right)^3\right)^{1-n}.
\end{equation}
This is permissible by the last assertion of \propref{table}. In the situation of \lemref{findcube} we then have $b_t\ge 2\mu^{1-n}$, since $\tau\ge\tau_{<t}$. Hence $|V\cap C|\ge |C|/b_t$. Property~\ref{dense} gives a triangle on these rows in the columns of $\Delta_t$. All the entries of this triangle were retained by \lemref{pattern}\textup{(a)}. This proves that every subgraph of minimum degree at least $101$ contains a $6$-cycle.

It remains to check the average degree of the incidence graph. Fix a column $i$ and choose one row for each different symbol occurring in this column. For any stage $t$ with $i\in\Delta_t$, these rows contain no triangle in the columns of $\Delta_t$, since such a triangle would use two equal entries in column $i$. By property~\ref{dense}, in each cube $C$ of stage $t$ we have chosen fewer than $|C|/b_t$ rows. Summing over the cubes, we see that the number of symbols in column $i$ is less than $N/b_t\le N/(2d)$. Thus we have fewer than $N/2$ symbols in total and at least $N/2$ rows, each giving rise to $d$ edges. It follows that the average degree is at least $d$.

Finally, given any desired minimum degree $D$, take $d\ge 2\max\{D,101\}$ in the construction and pass to a non-empty subgraph of minimum degree at least $\max\{D,101\}$. This graph is bipartite, contains no $4$-cycle by linearity, and contains a $6$-cycle by what we just proved. The conclusion about $C_6$-free subgraphs is inherited by taking subgraphs, which completes the proof.
\end{proof}

\section{Lists of copies of a small table}\label{lists}

We now turn to the proof of \propref{table}. We first describe how we will use a single position of stage $t$. We will see in \sect{encoding} that, within a cube containing a good row, the three letters at this position can be used as coordinates of a point in $\cA_t^3$. Fixing the letter opposite $i$ and varying the other two letters, while keeping all other positions fixed, amounts to varying the row within an $i$-square.

Suppose we place a copy of the table from \lemref{small} in $\cA_t^3$. We would like to give all points of this copy a common name, namely the name of the copy. Thus, if two of its points have the same letter opposite $i$, we can use this name to make the two corresponding rows agree in column $i$. To make sure that there are many copies to choose from, we will give each point a list of names. The crucial additional property of these lists is that on any small subset of a square we can make them pairwise disjoint at the expense of deleting only a constant number of names from each list.

\begin{lem}\label{list}
Let $\cT\subseteq [h]^3$ be a linear table with $m\ge 1$ rows and let $M>12$ be an integer. There exists $\zeta=\zeta(h,M)\in(0,1)$ such that the following holds for every $c\in\N$ and every sufficiently large prime $q$ depending on $h,M,c$. Write $\cA=\F_q^c$, $Q=q^c$, and call a subset of $\cA^3$ obtained by fixing one of the three letters a \emph{slice}.

There is a family of numbered copies of $\cT$ in $\cA^3$ and an ordered list of $M$ distinct names at each point of $\cA^3$ satisfying the following.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The sum of the sizes of all the copies is at most $3MQ^3$. At all but at most $8Q^3/M$ points, every name on the list is the number of a copy containing the point. Each exceptional point has $M$ private names, used at this point only.
\item Two distinct points of a slice having a common name on their lists differ in every component of each of the two non-fixed letters.
\item Given any set of at most $\zeta Q^2$ points in a slice, we can delete at most $12$ names from each of their lists so that the resulting lists are pairwise disjoint.
\end{enumerate}
\end{lem}
\begin{proof}
Choose $l:=\lceil 2MQ^3/m\rceil$ copies of $\cT$ independently at random as follows. For each of the three coordinates of $[h]^3$, choose $c$ independent uniformly random injections $[h]\to\F_q$, independently also for different coordinates. The $c$ images of a symbol, in order, constitute the letter replacing this symbol. The copies are numbered from $1$ to $l$, so even if the same copy is chosen twice the two names are different.

Each given point lies in a given random copy with probability $m/Q^3$, since the images of the $m$ rows are distinct and each is uniformly distributed in $\cA^3$. List the first $M$ copies containing the point if there are at least $M$ such copies, and otherwise give it $M$ private names. The number of copies containing the point has a binomial distribution of mean $\nu=lm/Q^3\ge 2M$ and variance at most $\nu$. By Chebyshev's inequality, the probability of getting fewer than $M$ copies is at most $\nu/(\nu-M)^2\le 4/\nu\le 2/M$. Thus, by Markov's inequality, with probability at least $3/4$ at most $8Q^3/M$ points receive private names. Since $lm\le 2MQ^3+m\le 3MQ^3$ for $q$ sufficiently large, this gives~\textup{(a)}. Part~\textup{(b)} follows from linearity of $\cT$ and the fact that each of the maps into $\F_q$ is injective.

For the proof of~\textup{(c)}, call an occurrence of a name in a list at a point of a set $S$ \emph{repeated} if the name also occurs on the list of some other point of $S$. We claim that with probability $1-o(1)$ every set $S$ as in~\textup{(c)} has at most $12|S|$ repeated occurrences. Let us first see why this suffices. Some point of $S$ has at most $12$ repeated occurrences on its list. Delete these names from its list and put this point aside. Its remaining list is disjoint from all the lists still under consideration. Applying the same argument to the remaining set of points and continuing in this manner gives~\textup{(c)}.

Fix a slice and a set $S$ of $s\ge 1$ points in it, and put $u:=s/Q^2\le\zeta$. Let $X$ count the points of $S$ in a single random copy. We have, for $2\le j\le h$,
\begin{equation}\label{tail}
 \Pr(X\ge j)\le \frac hQ\binom hj(2u)^j.
\end{equation}
Indeed, expose first the injections in the fixed coordinate. The probability that any one of the $h$ symbols maps to the prescribed letter is at most $h/Q$. If this happens, there is a unique such symbol, and the rows with this symbol have pairwise distinct symbols in each of the other two coordinates. In particular, there are at most $h$ of them. Pick any $j$ of these rows, and expose their two remaining letters one row at a time. Conditional on the previous images, in each of the $2c$ injections we still have at least $q-h$ choices, uniformly and independently. The conditional probability of hitting $S$ is therefore at most
\[
  \frac{s}{(q-h)^{2c}}=u\left(\frac{q}{q-h}\right)^{2c}\le 2u,
\]
provided $q$ is sufficiently large in terms of $h,c$. A union bound over the choices of the $j$ rows gives~\eqref{tail}.

Write $Y:=\max\{X-1,0\}$. The copy in question contributes at most $2Y$ repeated occurrences, since it contributes none if $X\le 1$, and otherwise at most $X\le 2(X-1)$. By~\eqref{tail},
\begin{align*}
 \E[u^{-Y}]
 &\le 1+\sum_{j=2}^h u^{1-j}\Pr(X\ge j)
 \le 1+\frac{hu}Q\sum_{j=2}^h\binom hj2^j
 \le 1+\frac{h3^h u}Q.
\end{align*}
For the $l$ independent copies let $Y_1,\ldots,Y_l$ be the corresponding random variables. Taking products and using $l\le 3MQ^3$ and $uQ^2=s$, we obtain
\[
 \E\left[u^{-\sum_{a=1}^l Y_a}\right]\le \exp(3Mh3^h s).
\]
Thus, by Markov's inequality, using $0<u<1$, we obtain
\[
 \Pr\left(\sum_{a=1}^l Y_a\ge 6s\right)
 =\Pr\left(u^{-\sum_{a=1}^l Y_a}\ge u^{-6s}\right)
 \le \exp(3Mh3^h s)u^{6s}.
\]

There are $3Q$ slices and at most $\binom{Q^2}s\le (\mathrm e/u)^s$ choices of $S$ in a given slice. Hence, the probability of a violation of our claim is at most
\[
 3Q\sum_{1\le s\le\zeta Q^2}
       \left(C\left(\frac{s}{Q^2}\right)^5\right)^s,
 \qquad C:=\exp(1+3Mh3^h).
\]
Choose $\zeta>0$ such that $C\zeta^5\le 1/2$. For $s\le Q$, the contribution is bounded by $3Q\sum_{s\ge 1}(C/Q^5)^s=o(1)$, while for $s>Q$ it is at most $3Q\sum_{s>Q}2^{-s}=o(1)$. This proves the claim. In particular, with positive probability all three properties hold simultaneously. Note that $\zeta$ is independent of $c$.
\end{proof}

\section{Filling in the table}\label{encoding}

\subsection{Two ways of specifying a row}

We first introduce coordinates on cubes and grids. Fix a position $p\in P_t$ and an axis $(p,e)$. For a row $x\in\Omega$ we define its \emph{cube letter} on this axis to be
\begin{equation}\label{ratio}
  \left(\frac{x^{(p,e,\beta)}_g}{x^{(p,e,\beta)}_e}
       \ \middle|\ g\in E,\ g\cap e=\emptyset,\ \beta\in\cV_{>t}\right)
   \in\cA_t,
\end{equation}
where we put a ratio equal to zero if its denominator vanishes. This convention will only be needed for auxiliary rows. Write $z_p(x)\in\cA_t^3$ for the triple of cube letters at $p$, listing the axes opposite the three elements of $\Delta_t$ in increasing order of these elements.

Within a cube of stage $t$ containing a good row, all denominators in~\eqref{ratio} for this stage are non-zero. By~\eqref{private}, performing an operation with letter $s$ adds $s$ to the corresponding cube letter and leaves all other cube letters of the same stage unchanged. Hence
\[
  x\longmapsto (z_p(x))_{p\in P_t}
\]
is a bijection from this cube to $(\cA_t^3)^{P_t}$. In particular, if we fix all the letters at positions other than $p$ and also fix the letter opposite $i$ at $p$, then the remaining rows form precisely one $i$-square at $p$.

Consider now an $i$-grid containing a good row. We distinguish a row of this grid, called its \emph{origin}, by requiring all the cube letters on axes whose sources contain $i$ to be zero. To find this row, start anywhere in the grid and go through the stages in increasing order. At each stage set the cube letters on the axes in question to zero by adding their negatives. This is possible, since the necessary source coordinates remain non-zero throughout the grid. Later stages do not affect the private copies at this stage. This also proves uniqueness, since starting at a fixed row the operations to be used at each stage are forced, once the previous operations have been performed.

The letters taking the origin to a row $x$ of the grid are called the \emph{grid letters} of $x$ in column $i$. At each position $p$ involving $i$, the two grid letters form an ordered pair, ordered as in $z_p(x)$ with the letter opposite $i$ omitted. By commutativity, applying a single operation in the grid adds its letter to the corresponding grid letter, leaving all other grid letters unchanged.

\begin{obs}\label{translation}
Fix an $i$-grid containing a good row and $p\in P_t$ with $i\in\Delta_t$. Prescribing the grid letters at all stages before $t$ determines a bijection from $\cA_t^2$ onto a slice of $\cA_t^3$, taking the pair of grid letters at $p$ to $z_p(x)$. The bijection fixes the letter opposite $i$ and is a translation in each of the two other coordinates. It can be computed without using the vector indexed by $\ast$ or any of the factors $\rho_{p,e,g}$.
\end{obs}
\begin{proof}
Starting at the origin, perform the prescribed earlier operations. Read the resulting three cube letters at $p$. At stage $t$ the two operations at $p$ in our grid add the given pair of grid letters to the two corresponding cube letters. The other operations of the grid at this and later stages do not affect any of the private copies on any of the three axes at $p$. This gives the asserted bijection. The last statement follows since the procedure for finding the origin and reading the ratios uses only private copies, including the private copies of $x^\ast$, on which the factors $\rho_{p,e,g}$ do not occur.
\end{proof}

For a prescribed earlier sequence it may happen that a denominator of the letter opposite $i$ is zero. This is harmless, since this letter is fixed on the slice. The two letters which we translate always have non-zero denominators. For example, if $i<j<k$ and the three cube letters after performing the earlier operations are $(a,b,c)$, the bijection for column $i$ at this position is
\[
                   (u,v)\longmapsto (a,b+u,c+v).
\]
Thus a point $(a,b',c')$ on the slice determines the two grid letters as $(b'-b,c'-c)$. We will use both directions of this correspondence.

\subsection{Names, indices and addresses}

At stage $t$ let $\cT_t\subseteq[h_t]^3$ be a table of size $m_t$ as in \lemref{small} for a number $\eps_t>0$ to be chosen later. Apply \lemref{list} with this table, $M=M_t$, $c=c_t$ and denote the resulting constant by $\zeta_t$. We use the same system of lists at every position of stage $t$. Number the $m_t$ points of each copy in an arbitrary fixed order. A private name is associated with just one point, to which we give number $1$.

The entry in column $i$ of a good row $x$ will consist of its $i$-grid and a sequence of names, one for each position involving $i$. We include $i$ itself in the symbol, to keep the sets of symbols disjoint. At a given position we will read a point on a slice, and select one of the names on its list. There are two numbers associated to this choice which it is important to distinguish.
\begin{itemize}
\item Given the point, the \emph{index} in $[M_t]$ specifies which name on its list we choose.
\item Given the name, the \emph{point number} in $[m_t]$ specifies which point of the named copy we read.
\end{itemize}
Neither number is included in the entry. In particular, two different points may write the same name even if this name occurs at different indices on their respective lists.

Let us explain a difficulty in deciding which point to read. Suppose that two rows of the same $i$-grid have written the same names at all stages before $t$, and their grid letters agree from stage $t$ onwards. We would like to make them agree in column $i$. If we simply use their actual cube letters, we may be reading points in different slices, since their earlier grid letters might be different. To remedy this, we will use the \emph{same guess} for the earlier grid letters of both rows. On the other hand, to create a triangle we need a position at which all three columns read the actual cube point of a given row. We will therefore use one position for every possible triple of guesses.

At first sight there seem to be far too many possibilities for the earlier grid letters, since the sizes of their alphabets depend on $q$. The crucial observation is that given the names already written, we only need to guess one point number per earlier position.

More precisely, put
\[
 D_t:=\prod_{w<t}m_w^{J_w},\qquad J_t:=D_t^3.
\]
We use the convention that an empty product is $1$. Thus $D_1=J_1=1$. The \emph{address} of a row in column $i$ before stage $t$ is the sequence of its point numbers at all earlier positions, inserting a $1$ at every position not involving $i$. We identify the set of all possible strings, allowing arbitrary numbers also at the padded positions, with $[D_t]$. Index $P_t$ bijectively by $[D_t]^3$, with one component for each column of $\Delta_t$. Each position thus suggests a particular earlier address to each of its three columns.

Here is the rule for writing the name at $p\in P_t$ in column $i\in\Delta_t$. In the given grid, take the previously written names from stages $w<t$ and decode them using the address suggested for $i$ by $p$. This gives a sequence of guessed grid letters for these earlier stages. Use the bijection from Observation~\ref{translation} corresponding to this guess on the \emph{actual} pair of grid letters of $x$ at $p$. Read the resulting point, write the name specified by the chosen index on its list, and remember the point number for the address at subsequent stages.

To decode names with a proposed sequence of point numbers, proceed in the same order. For each position, the bijection used there is already determined by the names from strictly earlier stages and the suggestion at that position. Find the indicated point of the given name and invert the bijection to obtain the two grid letters. If the point number is invalid or the point does not belong to the specified slice, return the zero pair at that position. This defines the procedure also for guesses which cannot occur. There is no circularity in the definition, since computing the bijection at any position involves decoding only strictly earlier stages, and at stage $1$ the guess is empty.

\begin{lem}\label{decode}
In a fixed $i$-grid containing a good row the following statements hold for every initial segment of the positions.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The names and the actual point numbers determine all grid letters in this segment.
\item The grid letters and the indices determine all names and point numbers in this segment.
\end{enumerate}
Both statements hold without using the vector $x^\ast$ or the factors $\rho_{p,e,g}$.
\end{lem}
\begin{proof}
By induction on the stages, the earlier names determine which bijection is used at each current position, since the suggested address is part of the specification of that position. With the true point number the point of the named copy is exactly the one at which we looked up the list. Inverting the bijection gives back the original pair of grid letters. Conversely, given the pair of letters we recover the point, and the index specifies its name and hence also the point number. This applies separately to each position of the current stage, so the segment may end within a stage. The last assertion follows from Observation~\ref{translation}.
\end{proof}

\subsection{Choosing the indices}

We now specify the random choices in our construction. Suppose that all choices at stages before $t$ have already been made. For $i\in\Delta_t$, partition the good rows in each $i$-grid into \emph{cells} by grouping together the rows having
\begin{itemize}
\item the same names in column $i$ at all stages before $t$, and
\item the same grid letters in column $i$ at all stages from $t$ onwards, including $t$.
\end{itemize}
A cell is always understood to specify also its column, grid and stage. We choose a single index for each pair consisting of a cell and a position $p\in P_t$. All the rows of the cell use this index at $p$ in the given column. They apply the same bijection to the same pair of grid letters, so they write the same name. In particular, two rows in the same cell in a column will continue to write the same names in this column at all subsequent stages, by induction.

For every good row $x$, there is a unique position $p_t(x)\in P_t$ indexed by the three actual addresses of $x$ before stage $t$ in the columns of $\Delta_t$. By \lemref{decode}, at this position all three columns read the actual point $z_{p_t(x)}(x)$. We require the indices of the three cells containing $x$ in these columns to be equal at this particular position.

Let us verify that these requirements involve disjoint triples of cell-position pairs. Indeed, if two rows of the same cell in column $i$ have the same position $p_t(x)$, they have the same earlier address in column $i$. They also have the same earlier names, so their earlier grid letters are identical by \lemref{decode}. Since their grid letters from stage $t$ onwards are identical by the definition of a cell, the two rows coincide. The same argument shows that each cell has at most $D_t$ rows.

For each required triple we take one uniform index in $[M_t]$, and for each remaining cell-position pair we also take one uniform index in $[M_t]$, all these choices being mutually independent. We emphasize the following consequence which will be used in \sect{links}. Conditional on the choices at all previous stages, \emph{within any one column} all cell-position indices at stage $t$ are independent and uniform. Indeed, each of the disjoint triples contains just one pair from that column.

\subsection{Finding a triangle in a cube}

The following lemma is deterministic. It is valid for any choice of the indices subject to the above requirements, even if subsequently we discard an arbitrary subset of the good rows.

\begin{lem}\label{triangle}
For $t\in[T]$, write
\[
  \gamma_t:=\left(2b_tJ_t\prod_{w\le t}M_w^{3J_w}\right)^{-1}.
\]
If $M_t\ge 16b_tJ_t$ and $\eps_t\le\gamma_t/(3M_t)$, then property~\ref{dense} of \propref{table} holds at stage $t$.
\end{lem}
\begin{proof}
Let $C$ be a cube of stage $t$ and suppose we are given a set $A$ of at least $|C|/b_t$ good rows in $C$. At any fixed position $p\in P_t$, the point $z_p(x)$ takes each value in $\cA_t^3$ equally often on $C$. By \lemref{list}\textup{(a)}, for at most $8|C|/M_t$ rows of $C$ this point has private names. Discard from $A$ each row $x$ for which this happens at its own position $p_t(x)$. By a union bound we discard at most $8J_t|C|/M_t\le |C|/(2b_t)$ rows.

Among the remaining rows, take a largest class $A'$ with the same position $p_t(x)=p$ and the same sequence of indices up to and including stage $t$ in each of the three columns of $\Delta_t$. There are at most $J_t\prod_{w\le t}M_w^{3J_w}$ classes, so $|A'|\ge \gamma_t|C|$.

For each fixing of all cube letters of stage $t$ away from $p$, consider the copies of $\cT_t$ at $p$ separately. Since there are $|C|/Q_t^3$ such fixings, the sum of the sizes of these copies, counted with multiplicity, is at most
\[
  \frac{|C|}{Q_t^3}\cdot 3M_t Q_t^3=3M_t|C|.
\]
Every row in $A'$ chooses a single one of these copies at $p$, common to the three columns, since all three use the same index on the list of the true cube point. By averaging, some copy is chosen by at least $\gamma_t m_t/(3M_t)\ge\eps_t m_t$ rows of $A'$. These rows correspond to distinct points of this copy, since all other positions in the cube are fixed. By \lemref{small} they contain a triangle in the three letters at $p$.

It remains to show that this gives a triangle of \emph{entries} in the final table. Consider two of the three rows agreeing in the letter opposite $i\in\Delta_t$. They belong to the same $i$-square at $p$, and hence to the same $i$-grid, and their grid letters in this column coincide everywhere except possibly at $p$. Their indices up to stage $t$ are the same in this column by the choice of $A'$. Thus their names before stage $t$ agree by \lemref{decode}. At stage $t$ they use the same bijections, the same grid letters and the same indices at all positions other than $p$, and at $p$ they both write the name of the chosen copy. From then on they have identical previous names and identical remaining grid letters in column $i$, and hence belong to the same cell whenever this column is used. They therefore agree in column $i$ of the final table. Applying this argument to each of the three pairs proves the assertion.
\end{proof}

\section{Pairs of equal entries}\label{links}

We call two distinct good rows $x,y$ \emph{linked in column $i$} if their entries in column $i$ are equal. In particular, they are in the same $i$-grid. Consider the last position $p$ at which their grid letters in this column differ, say $p\in P_t$ and $\Delta_t=\{i,j,k\}$. We call $p$ the last position of the link, $t$ its stage and $ij,ik$ its sources.

\begin{lem}\label{linear}
At the last position of a link, each of the two grid letters in the column of the link differs in every component between the two rows. Furthermore, the table is linear.
\end{lem}
\begin{proof}
The two rows have identical earlier names in column $i$, so they use the same bijection at $p$. They read distinct points of one slice, since their pairs of grid letters are different, and write the same name. By \lemref{list}\textup{(b)} both moving letters differ in every component. As the bijection acts by translations on these two letters, the same holds for the grid letters.

Suppose that $x,y$ agree also in some other column $j'$. There are now two ways of taking $x$ to $y$, by the operations in their $i$-grid and by those in their $j'$-grid. We claim that the two tuples of operations coincide, extending each tuple by zero on the axes which do not belong to the respective grid. Indeed, perform both tuples in order of increasing stage, and consider the first stage at which the two tuples differ. At the start of this stage the two intermediate rows are identical. In a private copy corresponding to a differing component of an axis, the two resulting ratios in~\eqref{ratio} will differ by the difference of these components. The denominator here is non-zero, since the axis belongs to at least one of the two grids and its source coordinate is unchanged throughout the operations in that grid. No later operation changes this private copy, contradicting the fact that both tuples lead to $y$.

It follows that the only operations used have sources containing both $i$ and $j'$, i.e., their source is $ij'$. At most one axis at $p$ has this source, contradicting the first part of the lemma.
\end{proof}

We will need an upper bound on the number of possibilities for the other end of a link which is independent of $q$. More importantly, we need to list the possible operations between its ends before we choose the factors in~\eqref{action}.

\begin{lem}\label{neighbors}
For $1\le t\le T+1$, put
\[
 K_t:=dD_t\prod_{w<t}M_w^{J_w},\qquad D_{T+1}:=\prod_{w\le T}m_w^{J_w}.
\]
Given a good row $x$, we can list at most $K_t$ possibilities for the column and the tuple of operations taking $x$ to a row linked to it at a stage strictly before $t$. Given the lists from \lemref{list}, this enumeration can be performed without knowing the random indices, the factors $\rho_{p,e,g}$ or $x^\ast$.
\end{lem}
\begin{proof}
Guess the column $i$, and guess all the indices used by $x$ in column $i$ before stage $t$. There are at most $d\prod_{w<t}M_w^{J_w}$ possibilities. By \lemref{decode} we obtain the earlier names of $x$ in column $i$. A linked row $y$ in this grid has precisely the same names. Guessing its address before stage $t$, at a cost of at most $D_t$ choices, therefore gives us its earlier grid letters. From stage $t$ onwards its grid letters have to be those of $x$. Subtracting the grid letters of $x$ from the ones just obtained gives the desired operations. Guesses which do not correspond to genuine links are harmless.

For clarity, we may carry out this calculation on the projection of $x$ obtained by omitting the vector $x^\ast$ alone. We keep all its private copies. The algorithm for passing to the origin gives the grid letters of $x$ on this projection, and all the translations and the decoding are computed there as well. While the symbol contains the identity of the full grid, in this enumeration we only use the fact that the two rows have the same grid. Thus no test involving $x^\ast$ is needed.
\end{proof}

\subsection{The probability of many sparse pairs at a given stage}

Fix a set $S$ of $s$ good rows, and measure sparsity with respect to $S$. We say that two rows of $S$ \emph{pass the test} for stage $t$ in column $i\in\Delta_t$ if they are in the same $i$-grid, their last differing position in this grid belongs to $P_t$, and their names in column $i$ agree through stage $t$. This is a necessary condition for a link of stage $t$ in column $i$. The advantage of this weaker condition is that we can check it as soon as the indices of stage $t$ have been revealed.

\begin{lem}\label{prob}
Suppose that
\begin{equation}\label{tau}
 \tau_t=\frac{\zeta_t}{D_{t+1}}\qquad\text{and}\qquad
 \frac{12J_t}{M_t}\le b_t^{-8D_t}.
\end{equation}
Fix $i\in\Delta_t$ and $1\le h\le s$. Conditional on any outcome at the stages before $t$, the probability that at least $h$ rows of $S$ can be covered by disjoint pairs of rows passing the test for stage $t$ in column $i$, with both entries of each pair sparse, is at most $2^s b_t^{-4h}$.
\end{lem}
\begin{proof}
We only consider cells in column $i$ at stage $t$ containing at least one row of $S$ whose entry in this column is sparse. Fix one such representative per cell. All of these choices can be made before exposing any of the indices at stage $t$. In column $i$ we expose these indices in order of increasing position, exposing all indices at one position simultaneously.

Just before exposing the indices at a position $p\in P_t$, group the cells under consideration according to the following data,
\begin{itemize}
\item the $i$-grid,
\item all the names in column $i$ before $p$, including those at preceding positions of stage $t$,
\item all the grid letters in this column strictly after $p$.
\end{itemize}
These data are the same for all rows of any given cell. Within one group, all the cells use the same bijection at $p$, and thus read points of a single slice. Put $Q:=Q_t$. We claim that they read at most $\zeta_t Q^2$ distinct points.

Indeed, the names before $p$ are fixed within the group. By \lemref{decode}, giving the point numbers before $p$ determines the preceding grid letters of a representative. There are at most $D_{t+1}$ choices for these point numbers, since this even allows us to specify all the point numbers through the end of stage $t$. For each choice, the grid letters before and after $p$ are fixed, so the corresponding representatives all lie in one $i$-square at $p$. If any representative occurs in this square, the square is not crowded, by sparsity of that representative. Hence it contains fewer than $\tau_tQ^2$ rows of $S$. Summing over the choices gives at most $D_{t+1}\tau_t Q^2=\zeta_t Q^2$ representatives, as claimed.

Apply \lemref{list}\textup{(c)} to the set of distinct points read by the group, marking at most $12$ names on each list so that the unmarked lists of distinct points are disjoint. Make these markings by a fixed rule before exposing the indices at $p$. The markings are only used in our analysis, i.e., the indices are still chosen from the full lists.

Consider now a pair as in the lemma, and let $p$ be its last differing position. The rows belong to different cells, since their grid letters differ at $p$. Their cells belong to the same group at $p$, since their preceding names and subsequent grid letters agree. As their points at $p$ are distinct and the names they write agree, at least one of the two cells chooses a marked name at $p$.

Call a cell bad if it chooses a marked name at least once during stage $t$. For any $a$ specified distinct cells, the probability that all of them are bad is at most
\[
 \left(\frac{12J_t}{M_t}\right)^a.
\]
To see this, specify one position for each of the $a$ cells, in at most $J_t^a$ ways. Conditional on what has been exposed in this column before a specified position, the probability that each of the $a'$ cells assigned to it chooses a marked name there is at most $(12/M_t)^{a'}$. Here we use the conditional independence within one column established in \sect{encoding}. Multiplying these conditional bounds over the positions gives $(12/M_t)^a$ for a fixed assignment. In particular, the fact that the markings can depend on previous choices causes no problem.

Covering at least $h$ rows takes at least $h/2$ disjoint pairs, and for each pair we need an endpoint in a bad cell. As each cell contains at most $D_t$ rows, we need at least $\lceil h/(2D_t)\rceil$ bad cells. There are at most $s$ cells under consideration, hence at most $2^s$ ways of specifying a subset of them. A union bound and~\eqref{tau} give the desired upper bound
\[
 2^s\left(\frac{12J_t}{M_t}\right)^{\lceil h/(2D_t)\rceil}
 \le 2^s b_t^{-4h}.\qedhere
\]
\end{proof}

\section{Counting sets of rows}\label{trees}

It remains to show that we can make property~\ref{sparse} hold for \emph{all} subsets of a set of at least $N/2$ good rows simultaneously. The difficulty with simply applying \lemref{prob} and taking a union bound over the $\binom Ns$ possible sets of $s$ rows is that $N$ can be arbitrarily large compared to the parameters $b_t$.

To overcome this difficulty, we will only count sets of rows which can be connected by a tree of links. Suppose for instance that we knew that a set of $s$ rows can be connected using only links of stages strictly before $t$. Given one of the rows, by \lemref{neighbors} specifying the remaining rows along a tree costs us at most $K_t^{s-1}$ choices for a fixed tree structure. If, in addition, we knew that at least half the rows are covered by disjoint sparse pairs in some fixed column $i$ at stage $t$, then \lemref{prob} would give us a factor of $2^s b_t^{-2s}$, more than compensating for the above number of choices when $b_t$ is large compared to $K_t$. In general, there need not be a single stage $t$ with these properties. We will instead associate a possibly different stage with each row of the tree.

Given a red-blue coloring of $[d]$, call a link in column $i$ of stage $t$ \emph{selected} if $i$ is red and the two other elements of $\Delta_t$ are blue. Thus there is at most one column in which links of a given stage can be selected. Assume in the following that
\begin{equation}\label{K}
 b_t\ge K_t\quad\text{for all }t\in[T],
 \qquad 2^L\ge K_{T+1},
\end{equation}
where $L$ is a positive integer fixed before choosing $q$.

\subsection{Excluding short cycles of selected links}

The cycles considered in the following lemma are cycles on the set of rows, with links playing the role of edges. In particular, we will only exclude cycles whose links can all be selected by the \emph{same} coloring. This restriction is important since we do want to create many triangles in the table.

\begin{lem}\label{short}
For sufficiently large $q$, we can choose the factors $\rho_{p,e,g}$ and a set $U_0$ of at least $3N/4$ good rows such that the following holds for every choice of indices in \sect{encoding} and every red-blue coloring of $[d]$. There is no cycle of length at most $L$ on $U_0$ consisting of selected links in which consecutive links, including the last and the first, are in different columns.
\end{lem}
\begin{proof}
Fix a good row $x$. We first list all the sequences of operations which could give a walk starting at $x$ of length at most $L$ consisting of links. We use \lemref{neighbors} with $t=T+1$ repeatedly, always applying the operations we have just listed on the projection omitting the vector indexed by $\ast$. If, after performing the entire tuple of operations for one link, any coordinate of the projected row is zero, we stop this branch of the enumeration, since it cannot give a walk on good rows. We do not impose any non-vanishing condition on intermediate rows within a single link. We do not check any condition on the vector indexed by $\ast$. In particular, we do not yet check whether we return to the initial row. We have at most
\[
  \sum_{\ell=1}^L K_{T+1}^{\ell}
\]
possibilities, a number independent of $q$. The actual operations on the list can depend on $q$ and the lists of names, but are independent of all the factors $\rho_{p,e,g}$.

We only keep sequences in which at each step there is a last non-zero position, with both letters at this position non-zero in \emph{every} component, as required by \lemref{linear}. We further require that consecutive columns be distinct, also at the join, and that some common coloring selects all the steps. There is no need to specify a coloring as part of the list.

Let $P:=\sum_{t=1}^T J_t$. Choose elements $z$ and $r_{p,e,g}$ independently and uniformly at random in $\F\setminus\{0\}$, and set
\[
             \rho_{p,e,g}:=z^p r_{p,e,g}.
\]
Fix a sequence on our list of length $\ell$. Denote the last position of its $j$-th step by $p_j$ and the pair of sources there by $S_j$, for $j\in[\ell]$. Put $S_{\ell+1}:=S_1$. We will bound the probability that the sequence of operations takes $x^\ast$ back to itself as a projective vector.

To this end take a representative $v$ of $x^\ast$, viewed as a column vector with rows indexed by $E$. Each step consists of operations reading only coordinates indexed by edges through a common vertex, namely the column of the step. None of these coordinates is changed by any operation of this step. Thus the changes add up, with no products of parameters within the step. By~\eqref{action} the matrix of the $j$-th step on this vector is of the form
\[
  B_j(z)=I+\sum_{p=1}^{p_j} z^p A_{j,p}.
\]
Write $A_j:=A_{j,p_j}$. The only possibly non-zero columns of $A_j$ are the two indexed by $S_j$. For $e\in S_j$ and $g\in E$ we have
\begin{equation}\label{A}
  (A_j)_{g,e}=
  \begin{cases}
     0&\text{if }e\cap g\ne\emptyset,\\
     s_{j,e,g}\,r_{p_j,e,g}&\text{if }e\cap g=\emptyset,
  \end{cases}
\end{equation}
where $s_{j,e,g}$ is the component indexed by $(g,\ast)$ of the letter used on the axis $(p_j,e)$ at this step. By the restriction on the sequences we kept, all the $s_{j,e,g}$ in the second case are non-zero.

Consider the $2\times 2$ submatrix $H_j:=A_j[S_{j+1},S_j]$ with rows in $S_{j+1}$ and columns in $S_j$, ordering each pair of edges in a fixed way. Each edge of $S_j$ has one red and one blue endpoint, and the two edges have the same red endpoint and different blue endpoints. The same holds for $S_{j+1}$, with a different red endpoint. Consequently, an edge in either pair meets at most one edge in the other pair, namely at its blue endpoint. In particular each row and each column of $H_j$ has at most one zero.

It follows that at least one of the two products in the determinant of $H_j$ is non-zero. If just one is non-zero, $H_j$ is invertible. Otherwise the four entries use four distinct independent variables $r_{p_j,e,g}$. Given three of them there is at most one value of the fourth making the determinant zero. Thus, with probability at least $1-\ell/(q-1)$ all $H_j$ are invertible, by a union bound. We do not need independence between the different $H_j$.

Fix values of the $r_{p,e,g}$ with this property, leaving $z$ random. The coefficient of $z^D$, where $D:=\sum_{j=1}^\ell p_j$, in
\[
  v(z):=B_\ell(z)\cdots B_1(z)v
\]
is $w:=A_\ell\cdots A_1v$, since the only way to reach this degree is to take the leading term at every step. As $A_j$ reads only the two coordinates in $S_j$, we obtain
\[
   w|_{S_1}=H_\ell H_{\ell-1}\cdots H_1(v|_{S_1})\ne 0.
\]
Here $v|_{S_1}\ne 0$ since $x$ is good. Pick $g\in S_1$ with $w_g\ne 0$. On the other hand, $w_h=0$ for either $h\in S_\ell$, as both rows of $A_\ell$ indexed by $S_\ell$ are zero by~\eqref{A}. Fix one such $h$. If $v(z)$ and $v$ represent the same projective vector, then necessarily
\[
                 v_h v(z)_g-v_g v(z)_h=0.
\]
The left hand side is a polynomial of degree $D$ with leading coefficient $v_h w_g\ne 0$. It has at most $D$ roots in $\F$. Thus the total probability that our sequence returns to $x$ is at most
\[
  \frac{\ell+D}{q-1}\le\frac{L(1+P)}{q-1}.
\]

A union bound over the list for $x$ gives a probability of $o(1)$, uniformly in $x$, that any of its listed sequences returns. By linearity of expectation, we can fix the factors so that only $o(N)$ good starting rows admit such a return. Delete these rows. Since $(1-o(1))N$ rows were good to begin with, at least $3N/4$ remain for large enough $q$. A cycle as in the statement starting at any of the remaining rows would have given a return on its list, a contradiction.
\end{proof}

\subsection{A tree of links}

Fix the factors and $U_0$ as in \lemref{short}. We still make the random choices of indices on \emph{all} good rows, so the construction and the estimates in the preceding sections remain unchanged.

\begin{lem}\label{tree}
Suppose property~\ref{sparse} fails on some $R\subseteq U_0$. Then there is a non-empty set $S\subseteq R$ of $s$ rows forming the vertex set of a rooted ordered tree of links. Each row $x\in S$ has a mark $(t(x),i(x))$ with $t(x)\in[T]$ and $i(x)\in\Delta_{t(x)}$, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For each stage $t$ occurring in the marks, all rows marked with $t$ have the same marked column $i$. There are disjoint pairs of rows in $S$ linked at stage $t$ in column $i$, sparse in this column with respect to $S$, covering all rows marked with $t$.
\item Given the root and the ordered sequence of marks in preorder, we can list the possible trees, including their rows, before choosing any random indices, using at most
\[
              32^s\prod_{x\in S} b_{t(x)}^2
\]
possibilities.
\end{enumerate}
\end{lem}
\begin{proof}
Fix a collection of more than $16|R|$ disjoint pairs of equal sparse entries in $R$. By \lemref{linear}, each pair gives a link between two rows, and no two pairs give the same unordered pair of rows. Color the columns red and blue independently with probability $1/2$ each. Every link is selected with probability $1/8$, so there is a coloring selecting more than $2|R|$ of these links. Fix this coloring and keep just the selected links.

As long as some row belongs to at most two of the remaining links, remove this row and all links incident with it. The number of links stays strictly larger than twice the number of rows. Thus we end up with a non-empty graph of minimum degree at least three. In this graph the links incident with any given row are in distinct columns, since we started with disjoint pairs of entries. Their stages are distinct as well, since at most one column is selected at any one stage.

From each remaining row direct an arrow to each of three distinct neighbors of our choice. An edge may receive arrows in both directions. Take one connected component of the graph of arrows, ignoring the directions, and let $S$ be its vertex set. For each $x\in S$, set aside the outgoing arrow at $x$ whose stage is largest, and record its stage $t(x)$ and its column $i(x)$. The arrows set aside at any fixed stage $t$ give the pairs in~\textup{(a)}, counting a pair only once if both directions occur. Indeed, their column is the unique selected column at stage $t$, every marked row is covered, and sparsity is preserved since $S\subseteq R$.

Consider the two outgoing arrows left at each row $x$. Both have stages strictly smaller than $t(x)$. The underlying simple graph of these arrows has minimum degree at least two, since each row still points to two distinct neighbors. Thus each of its components contains a cycle. On such a cycle all links are selected and consecutive links have distinct columns. By \lemref{short} each component has more than $L$ rows. Take a spanning tree of each component and join these trees to a spanning tree of $S$ using fewer than $s/L$ of the arrows we set aside. This is possible since the original graph of arrows on $S$ was connected.

It remains to count the possibilities for this tree. Choose a root and order the children of each vertex arbitrarily. We encode the shape of the rooted ordered tree by recording the down-steps and up-steps of its depth-first traversal, using at most $2^{2s-2}$ choices. For each tree edge, specify a direction in which it was used as an arrow and whether it was used for joining components. There are at most $4^{s-1}$ choices for this information. For an edge inside a component, choose a direction which was not set aside. We need only consider specifications in which at most two such arrows leave each vertex and fewer than $s/L$ edges are joining edges.

The shape and the given preorder sequence now specify the mark at each vertex of the abstract tree. Starting at the given root, determine the rows in tree order. For an arrow inside a component with tail $x$, the stage of the link is strictly before $t(x)$. Thus, given either of its endpoints, the other one can be specified in at most $K_{t(x)}\le b_{t(x)}$ ways by \lemref{neighbors}. This is valid even if $x$ is the child, since its mark is already specified. For each joining edge we use the bound $K_{T+1}\le 2^L$. Hence the number of possibilities is at most
\[
  2^{2s-2}4^{s-1}(2^L)^{s/L}\prod_{x\in S}b_{t(x)}^2
  \le 32^s\prod_{x\in S}b_{t(x)}^2.
\]
We may discard any specifications giving repeated rows or rows outside $U_0$. All the enumerations used here are independent of the random indices, as required.
\end{proof}

\begin{lem}\label{discard}
Suppose that~\eqref{tau} and~\eqref{K} hold for all stages, and that
\begin{equation}\label{sum}
             96\cdot 2^T\sum_{t=1}^T b_t^{-2}\le\frac1{10}.
\end{equation}
There is a choice of the indices and a subset $U\subseteq U_0$ of size at least $N/2$ for which property~\ref{sparse} holds.
\end{lem}
\begin{proof}
Fix a row of $U_0$ as a root, a number $s$, and a sequence of $s$ marks. We can ignore sequences in which the same stage is marked with two different columns. Consider any one of the trees on the list in \lemref{tree}\textup{(b)}, and let $S$ be its set of rows. Both $S$ and the sparsity of its entries with respect to $S$ are fixed before we choose the indices.

For each stage $t$ occurring in the marks, let $h_t'$ be the number of rows marked with $t$, and let $i$ be the corresponding column. A necessary condition for \lemref{tree}\textup{(a)} is that at least $h_t'$ rows of $S$ can be covered by disjoint sparse pairs passing the test for stage $t$ in column $i$. Call this event $F_t$. By \lemref{prob}, conditional on all the choices at stages strictly before $t$, its probability is at most $2^s b_t^{-4h_t'}$. The event $F_t$ is determined by the choices through stage $t$. We may therefore condition on all the choices before the last marked stage, bound the probability of its event, and repeat for the preceding marked stages. This gives
\[
  \Pr\left(\bigcap_{t:\,h_t'>0} F_t\right)
  \le\prod_{t:\,h_t'>0} 2^s b_t^{-4h_t'}
  \le 2^{Ts}\prod_{x\in S} b_{t(x)}^{-4},
\]
where we put $h_t'=0$ for unused stages. We have not conditioned on the edges of the tree being links. We only used the tree to enumerate the sets $S$ for which the events have to be considered.

By \lemref{tree}\textup{(b)} and a union bound, the probability for our fixed root that any listed tree satisfies all of its necessary conditions is at most
\begin{align*}
 \sum_{s\ge 1} 32^s2^{Ts}
   \sum_{\substack{t_1,\ldots,t_s\in[T]\\ i_j\in\Delta_{t_j},\ j\in[s]}}
       \prod_{j=1}^s b_{t_j}^{-2}
 &=\sum_{s\ge 1}\left(96\cdot 2^T\sum_{t=1}^T b_t^{-2}\right)^s\\
 &\le\sum_{s\ge 1}10^{-s}=\frac19<\frac18.
\end{align*}
Here we simply allowed all three possible marked columns for each occurrence of a stage in the sum.

It follows that we can fix the indices so that fewer than $N/8$ roots in $U_0$ admit such a tree. Delete all these roots and denote the remaining set by $U$. Then $|U|\ge 3N/4-N/8>N/2$. If property~\ref{sparse} were to fail on a subset of $U$, \lemref{tree} would produce a tree with root in $U$ satisfying all the above necessary conditions, a contradiction.
\end{proof}

\section{Choice of the parameters and proof of \propref{table}}\label{finish}

We finish by verifying that we can indeed choose the parameters in the order required by the proof. The issue here is that the number $|\cV_{>t}|$ of vectors at stages after $t$, and hence also the length $c_t$ of a letter at stage $t$, depend on the numbers of positions at \emph{later} stages. We have to choose $b_t$ and $\tau_t$ before knowing either of these two quantities.

\begin{proof}[Proof of \propref{table}]
Fix $d$ and the ordering of the $T$ triples. Proceed in order of increasing $t$ from $1$ to $T$. When we reach stage $t$, all the parameters $J_w,M_w,m_w,\tau_w$ for $w<t$ have already been fixed. In particular, we know $D_t$, $K_t$ and $\eta_t$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Choose an integer $b_t\ge\max\{2d,K_t\}$ satisfying~\eqref{bfirst} and any further prescribed lower bound in terms of earlier parameters. Also require $b_t^2\ge 960\cdot 2^T T$, which ensures~\eqref{sum} when summed over the stages.
\item Set $J_t=D_t^3$ and choose an integer
\[
 M_t\ge\max\{16b_tJ_t,12J_tb_t^{8D_t}\}.
\]
This choice ensures the second inequality in~\eqref{tau} and fixes $\gamma_t$ in \lemref{triangle}.
\item Choose $0<\eps_t\le\gamma_t/(3M_t)$ and apply \lemref{small} to obtain $\cT_t\subseteq[h_t]^3$ with $m_t$ rows. We now know $D_{t+1}=D_tm_t^{J_t}$.
\item Take $\zeta_t$ from \lemref{list} with $h=h_t$, $M=M_t$ and put $\tau_t=\zeta_t/D_{t+1}$. This is possible even though we do not yet know the length $c_t$ of a letter, since $\zeta_t$ in that lemma is independent of $c_t$.
\end{enumerate}
Having completed this procedure, choose $L$ with $2^L\ge K_{T+1}$. We can now construct the index set $\cV$ backwards and determine all letter lengths. Choose a sufficiently large prime $q$, so that all the estimates in \sect{density} and \lemref{short} hold and we can fix a system of lists as in \lemref{list} at each stage. The probability bound for each starting row in \lemref{short} is uniform over these systems of lists.

Choose the factors and $U_0$ according to \lemref{short}, then choose the indices and $U$ according to \lemref{discard}. The table restricted to $U$ is linear by \lemref{linear}, satisfies property~\ref{dense} by \lemref{triangle} and satisfies property~\ref{sparse} by \lemref{discard}. This proves \propref{table}, and hence completes the proof of \thmref{main}.
\end{proof}

\end{document}